\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={Alpöge's uniform Bombieri–Lang theorem resolves the Erdős–Ulam problem in every dimension: sets of points with rational pairwise distances lie in hypersurfaces of explicitly bounded degree},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable 5.2 (Anthropic) at effort max}}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\hinf}{\widehat{\infty}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareMathOperator{\ack}{ack}
\DeclareMathOperator{\Rat}{Rat}

\title{Alpöge's uniform Bombieri–Lang theorem resolves the Erdős–Ulam problem in every dimension: sets of points with rational pairwise distances lie in hypersurfaces of explicitly bounded degree}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\thanks{No human author is claimed. Section~\ref{sec:checks} says which model did what and how the paper was checked.}
\and Claude Fable 5.2 (Anthropic) at effort max}
\date{Version 3, 8 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For every $n\ge 2$, no set of points of $\R^n$ with rational pairwise distances is dense: every such set lies in a hypersurface of degree at most $2^{2n}\ack(23,3n+1)$, with $\ack$ the Ackermann function. This resolves the Erd\H{o}s--Ulam problem, posed for the plane, in every dimension. The proof rests on the uniform Bombieri--Lang theorem announced by L.~Alp\"oge and an anonymous collaborator on 7~December 2026 as a Lean statement, whose proof has not appeared. In the plane this completes, with explicit bounds, the reductions of Tao and of Shaffaf to the Bombieri--Lang conjecture and, using also the announced uniform Mordell bound, the cardinality bound of Ascher, Braune and Turchet for sets in general position. What we add is geometric: compactified over the quadric of M\"obius geometry, the variety of points at rational distance from $2n$ points in general position has only ordinary double points and ample canonical class, and the distance hypersurface of $m$ such points, about which Shaffaf asked, is of general type exactly when $m\ge 2n+1$.
\end{abstract}

\section{Introduction}\label{sec:intro}

We show that a \emph{rational-distance set}, that is, a set of points of $\R^n$ any two of which are at rational Euclidean distance, always lies in a real hypersurface whose degree is bounded explicitly in terms of $n$ alone, for every $n\ge 2$ (Theorem~\ref{thm:main}). In particular no such set is dense. For the plane, whether a dense rational-distance set exists is the Erd\H{o}s--Ulam problem; so the problem is resolved, and so is its analogue in every dimension. The proof rests on a theorem announced by L.~Alp\"oge and an anonymous collaborator \cite{A}, whose proof has not appeared; Section~\ref{ssec:rest} says exactly what is used.

Ulam raised the problem after a theorem of Anning and Erd\H{o}s on sets with integral distances \cite{AE} (\cite[Problem~1]{T}, \cite[Question~1]{ABT}; for its history see \cite[Section~1]{SdZ}). It is Problem~\#212 of the Erd\H{o}s Problems database \cite{B}, which lists the places where Erd\H{o}s stated it.

Throughout, $\ack$ is the Ackermann function on pairs of natural numbers, defined by $\ack(0,b)=b+1$, $\ack(a+1,0)=\ack(a,1)$ and $\ack(a+1,b+1)=\ack(a,\ack(a+1,b))$; it is increasing in each argument. For $n\ge 2$ we put
\[
\Delta_n=2^{2n}\ack(23,3n+1).
\]

\begin{theorem}[from the announced Theorem~\ref{thm:ubl}]\label{thm:main}
Let $n\ge 2$. Every rational-distance set in $\R^n$ is contained in the zero set of a nonzero polynomial in $\R[x_1,\dots,x_n]$ of degree at most $\Delta_n$. In particular no rational-distance set is dense in $\R^n$, or in any nonempty open subset of $\R^n$, and none is Zariski dense.
\end{theorem}

The proof gives a bound for the points at rational distance from finitely many given points, which we state separately. For $a\in\R^n$ put $\widehat a=(a,|a|^2,1)$ in $\R^{n+2}=\R^n\times\R\times\R$, and let $\hinf=(0,1,0)$. For points $a_1,\dots,a_m$ of $\R^n$ let $\Rat(a_1,\dots,a_m)$ be the set of all $x\in\R^n$ whose distance to each $a_i$ is rational.

\begin{theorem}[from the announced Theorem~\ref{thm:ubl}]\label{thm:anchored}
Let $n\ge 2$, and let $a_1,\dots,a_{2n}$ be points of $\R^n$, not all in one hyperplane, such that every $|a_i-a_j|^2$ is rational and every family of at most $n+1$ of the vectors $\widehat a_1,\dots,\widehat a_{2n},\hinf$ is linearly independent. Then $\Rat(a_1,\dots,a_{2n})$ is contained in the zero set of a nonzero polynomial in $\R[x_1,\dots,x_n]$ of degree at most $\Delta_n$.

The condition of linear independence holds when every $n+1$ of the points are affinely independent. For $n=2$ it holds for any four distinct points, and for $n=3$ it means that no three of the six points are on a line and no four on a circle.
\end{theorem}

For $n=2$ the statement is: if four distinct points of the plane, not all on a line, have mutual distances with rational squares, then all points at rational distance from each of the four lie on a curve of degree at most $16\ack(23,7)$.

\begin{theorem}[from the announced Theorems~\ref{thm:ubl} and~\ref{thm:count}]\label{thm:plane}
Put $\Delta=\Delta_2=16\ack(23,7)$ and $U=2(\Delta+2)^2+\ack(11,\Delta^2+7)+5$. Let $S\subset\R^2$ be a rational-distance set such that every line misses at least five points of $S$ and every circle misses at least four. Then $S$ is finite, and $\#S\le \Delta U$.
\end{theorem}

For a finite set $S$ the hypothesis of Theorem~\ref{thm:plane} is the \emph{general position} of Ascher, Braune and Turchet \cite[p.~1]{ABT}: no $\#S-4$ points of $S$ on a line and no $\#S-3$ on a circle. It holds when $\#S\ge 7$, no three points of $S$ are collinear and no four are concyclic. So a rational-distance set in the plane with no three points on a line and no four on a circle has at most $\Delta U$ points.

This bears on a second problem of the database \cite{B}, Problem~\#213: for $n\ge 4$, are there $n$ points of the plane with integral pairwise distances, no three on a line and no four on a circle? Erd\H{o}s stated it in the places listed there, and called it an old problem whose origin he could not trace \cite[Section~1.1]{GIP}. By Theorem~\ref{thm:plane}, and so given the announced theorems, there are no such points when $n>\Delta U$. Kreisel and Kurz found such sets of seven points \cite{KK}, and \cite{B} records no larger one (see also \cite[p.~1]{SdZ} and \cite[p.~2]{ABT}); for $8\le n\le\Delta U$ the question stays open as far as we know. That Lang's conjecture implies a bound on $n$ is \cite[Corollary~1.2]{ABT}. Unconditionally, Greenfeld, Iliopoulou and Peluse proved that such a set contained in the square $[-N,N]^2$ has $O((\log N)^{O(1)})$ points \cite[Corollary~1.3]{GIP}.

\begin{corollary}[from the announced Theorem~\ref{thm:ubl}]\label{cor:infinite}
An infinite rational-distance set in the plane has all but at most four of its points on a line, or all but at most three of its points on a circle.
\end{corollary}

The numbers four and three are attained: there are infinite rational-distance sets with exactly four points off a line, by a construction of Huff \cite{Hu}, and with exactly three points off a circle \cite[p.~2]{SdZ}.

The next result is geometric and does not depend on the announced statements. Here and below, a variety is \emph{of general type} if its smooth projective models have big canonical class, and $|x|^2$ also denotes the form $x_1^2+\dots+x_n^2$ on $\C^n$.

\begin{proposition}\label{prop:shaffaf}
Let $n\ge 2$ and $m\ge 1$, and let $a_1,\dots,a_m$ be points of $\R^n$ such that every family of at most $n+1$ of the vectors $\widehat a_1,\dots,\widehat a_m$, together with $\hinf$ when $m$ is odd, is linearly independent. Then the hypersurface
\[
w^2=\prod_{i=1}^{m}|x-a_i|^2
\]
in $\C^{n+1}$ is irreducible, and it is of general type if and only if $m\ge 2n+1$.
\end{proposition}

\subsection{What the theorems rest on}\label{ssec:rest}

Theorems~\ref{thm:main}, \ref{thm:anchored} and~\ref{thm:plane} and Corollary~\ref{cor:infinite} are deduced from two statements announced on 7~December 2026 by L.~Alp\"oge and an anonymous collaborator \cite{A}: a uniform form of the Bombieri--Lang conjecture (Theorem~\ref{thm:ubl} below), used for all four, and a uniform bound for the number of rational points of a curve of genus at least two (Theorem~\ref{thm:count}), used in addition for Theorem~\ref{thm:plane}. The two statements were made public as Lean~4 files, which fix them exactly. Each file states its theorem with \lean{sorry} in the place of the proof, and the proofs have not appeared at the time of writing; we have not seen them. We use the statements as the files print them, and Section~\ref{sec:announced} says which clauses we use and with which parameters. Proposition~\ref{prop:shaffaf} and all of Section~\ref{sec:quadric} are independent of them.

\subsection{Earlier work, and what is added}

\emph{The plane.} Tao \cite{T} showed that the Bombieri--Lang conjecture for surfaces over $\Q$ implies that a rational-distance set in the plane is not dense, and not Zariski dense \cite[Remark~5]{T}. He takes four points of the set in general position, by which he means outside a suitable hypersurface in the space of quadruples of points. Every point of the set then gives a rational point of the affine surface $V\subset\C^6$ defined by the four equations ``squared distance to the $j$-th point equals $r_j^2$'', so that it is enough to know that the rational points of $V$ are not Zariski dense \cite[Claim~3]{T}; and he proves that the blow-up of the closure of $V$ in $\PP^6$ at its singular points is of general type \cite[Theorem~4]{T}, by writing down differential forms, after a computation of van Luijk on perfect cuboids \cite{vL}. Kov\'acs \cite{Ko} gave a proof of Tao's Theorem~4 from the nature of the singularities of that closure. Independently \cite[p.~8]{S}, Shaffaf proved that the conjecture implies that no rational-distance set is dense in the plane \cite[Theorem~2]{S}: he shows that the double cover $z^2=\prod_{i}|x-a_i|^2$ of the plane attached to an even number $m\ge 6$ of points, not all on a line, is of general type \cite[Theorem~1]{S}, and applies this to six points of the set. Solymosi and de~Zeeuw had proved, using Faltings's theorem \cite{F}, that a rational-distance set meets a real algebraic curve with no line or circle among its components in finitely many points, and that if it has infinitely many points on a line or a circle then all but four, respectively three, of its points are there \cite[Theorems~2.1 and~2.2]{SdZ}. So under the conjecture a rational-distance set that is infinite has all but at most four of its points on a line or all but at most three on a circle: this is \cite[Remark~5]{T} and \cite[Corollary~1]{S}, and it is the statement of Corollary~\ref{cor:infinite}.

In the comments on his post, Tao notes that under the conjecture his argument shows that the points at rational distance from four given points in general position, at rational distances from each other, lie on finitely many algebraic curves (20~December 2014). Solymosi asked for a uniform bound on the number and the degree of these curves (23~December 2014), and Tao answered that this would follow if a uniformity claim were added to the conjecture, and that one should then also get a bound on the number of points of a rational-distance set in general position. Ascher, Braune and Turchet \cite{ABT} showed that Lang's conjecture implies such uniformity: there is a number $d$ such that every rational-distance set in the plane lies in a proper Zariski-closed subset of the plane whose components have degrees of sum at most $d$ \cite[Proposition~3.6]{ABT}, and the cardinality of a rational-distance set in general position is bounded \cite[Theorem~1.1]{ABT}. Their proof of the first statement takes any four distinct points of the set, and the number $d$ does not depend on the four points. They use the theorems of Caporaso, Harris and Mazur \cite{CHM} and of Hassett \cite{H}, which derive uniform bounds from Lang's conjecture (\cite[Theorems~2.3 and~2.4]{ABT}), they attribute the first use of uniformity for rational-distance sets to Makhul and Shaffaf \cite{MS}, and they prove Tao's Theorem~4 again, for any number $m\ge 4$ of points, by a criterion for varieties with non-canonical singularities \cite[Propositions~4.4 and~5.1]{ABT}. They also record that Pasten \cite{P} deduced a negative answer to the problem from the $abc$ conjecture \cite[p.~2]{ABT}. An $abc$ inequality over $\Q$ is among the statements announced in \cite{A} as well; we have not examined whether it has the form that Pasten's deduction needs, in which case it would give a second route to the answer in the plane. Corvaja, Turchet and Zannier \cite{CTZ} studied the surfaces of points at rational distance from three and from four points of the plane; the first is a K3 surface, the second is simply connected and of general type.

\emph{Higher dimension.} Shaffaf asked whether the distance hypersurface of $m$ points of $\R^n$, not all in a hyperplane, is of general type, and remarked that his method for the plane does not apply \cite[the Question after the proof of Theorem~1]{S}. Chow \cite{Ch} asked for the status of the analogue of the Erd\H{o}s--Ulam problem in $\R^n$ for $n\ge 3$, and reported that he had found no reference. Qiu \cite[Theorem~1.2]{Q} constructed, for every $n$, infinite rational-distance sets in $\R^n$ in which every $n+1$ points are affinely independent.

\emph{What is added.} For $n=2$ and without explicit constants, Theorems~\ref{thm:main}, \ref{thm:anchored} and~\ref{thm:plane} and Corollary~\ref{cor:infinite} are statements that these authors deduced from the conjecture: Theorem~\ref{thm:main} is \cite[Proposition~3.6]{ABT}, Theorem~\ref{thm:plane} is \cite[Theorem~1.1]{ABT}, Corollary~\ref{cor:infinite} is \cite[Remark~5]{T} and \cite[Corollary~1]{S}, and Theorem~\ref{thm:anchored} is what the proof of \cite[Proposition~3.6]{ABT} gives for four distinct points, which answers the question of Solymosi under Lang's conjecture. The conjecture itself is among the statements announced in \cite{A} (the clause \lean{BombieriLang} of the file \lean{BombieriLangConjecture.lean}, which we do not use and have not compared with the usual formulation). Relative to this work the present paper adds the explicit constants, Theorems~\ref{thm:main} and~\ref{thm:anchored} for $n\ge 3$, and Proposition~\ref{prop:shaffaf}. For $n\ge 3$ we know of no earlier proof that a distance variety is of general type, and the questions of Shaffaf and of Chow were open as far as we know; Proposition~\ref{prop:shaffaf} answers the question of Shaffaf for points in general position.

The method is that of the authors just named: the points at rational distance from given points are the images of the rational points of a cover of space on which the distances become functions, and one shows that this cover is of general type by examining its singularities. The difference lies in the compactification. In the closure in projective space used in \cite{T} and \cite{ABT}, the cover of the plane has two singular points at infinity that are not canonical, and in dimension $n$ the corresponding closure is singular, and not canonical, along a quadric of dimension $n-2$ (Remark~\ref{rem:plane}). We compactify $\R^n$ instead as the quadric of M\"obius geometry \cite[Chapter~2]{Ce}, on which the squared distance from a point is the quotient of the equations of two tangent hyperplane sections, and the cover has only ordinary double points. For $n=2$ this quadric is $\PP^1\times\PP^1$ in the coordinates $x_1\pm ix_2$; it is the base of Shaffaf's double cover \cite[proof of Theorem~1]{S}, and, blown up, of the description of the four-point surface by Corvaja, Turchet and Zannier \cite[Section~6]{CTZ}.

\subsection{The idea of the proof}\label{ssec:idea}

Let $\cM\subset\PP^{n+1}$ be the quadric that compactifies $\R^n$. The squared distance from a point $a$ is the quotient $\ell_a/\ell_\infty$ of the linear forms that cut out the tangent hyperplane sections $D_a$ and $D_\infty$ of $\cM$ at $a$ and at the point at infinity. The points at rational distance from $a_1,\dots,a_m$ are therefore images of rational points of the cover $Z\to\cM$ obtained by adjoining the square roots of these $m$ quotients; it has group $(\mathbb{Z}/2)^m$ and is branched along the $m+1$ tangent sections. Because the points are real, these sections are in the best possible position: the vectors that represent the points span subspaces on which the quadratic form of $\cM$ is Lorentzian, their orthogonal complements are positive definite, and this forces every intersection of tangent sections to be transversal. So $Z$ is smooth, except for ordinary double points over the $m+1$ points of tangency, and
\[
K_Z=\pi^*\Bigl(K_{\cM}+\tfrac12\bigl(D_{a_1}+\dots+D_{a_m}+D_\infty\bigr)\Bigr)=\pi^*\cO_{\cM}\bigl(\tfrac{m+1}{2}-n\bigr),
\]
an equality of divisor classes with rational coefficients; this class is ample exactly when $m\ge 2n$. For $m=2n$ the uniform Bombieri--Lang theorem, applied to the affine model $y_i^2=|x-a_i|^2$ of $Z$ in $\C^{3n}$, gives a polynomial of degree at most $\ack(23,3n+1)$ that vanishes at its rational points, and the norm of this polynomial down to $\C[x]$ has degree at most $2^{2n}$ times as much.

\subsection{What is not proved}

The proofs of the two announced statements are not public and are not part of this paper. For $n\ge 3$ we bound the degree of a hypersurface, not the number of points: by the theorem of Qiu quoted above, no bound on the cardinality can hold for sets in which every $n+1$ points are affinely independent. The bounds are not optimized, and the proof gives no description of the hypersurface. Proposition~\ref{prop:shaffaf} assumes general position; for $m$ points in special position that are not in a hyperplane, the question of Shaffaf stays open (Remark~\ref{rem:position}).

\subsection{Organization} Section~\ref{sec:announced} states the two announced theorems and relates the notion of general type of the Lean file to the usual one. Section~\ref{sec:quadric} contains the geometry and proves Proposition~\ref{prop:shaffaf}. Section~\ref{sec:proofs} proves Theorems~\ref{thm:anchored} and~\ref{thm:main}, and Section~\ref{sec:plane} proves Theorem~\ref{thm:plane} and Corollary~\ref{cor:infinite}. Section~\ref{sec:checks} says how the paper was produced and checked.

\section{The two announced statements}\label{sec:announced}

We state the two results of \cite{A} in the special cases that we use. The first needs the notion of general type of the Lean file, which is phrased with derivations and valuation rings.

\begin{definition}\label{def:gt}
Let $F$ be a finitely generated extension of a field $k$ of characteristic zero, and let $\partial_1,\dots,\partial_n$ be $k$-derivations of $F$. For an integer $r\ge 1$, an element $h\in F$ is \emph{regular of weight $r$} if for every discrete valuation ring $O$ with $k\subset O\subset F$ and fraction field $F$ there are $c\in O$ and $t_1,\dots,t_n\in O$ with $h=c\cdot\det\bigl(\partial_i t_j\bigr)^r$. The extension $F/k$ is \emph{of general type in the sense of \cite{A}} if there are a transcendence basis $z_1,\dots,z_n$ of $F$ over $k$, $k$-derivations $\partial_1,\dots,\partial_n$ of $F$ with $\partial_i z_j=\delta_{ij}$, an integer $r\ge 1$ and a nonzero $g\in F$ such that $g,gz_1,\dots,gz_n$ are regular of weight $r$.
\end{definition}

\begin{theorem}[L.~Alp\"oge and an anonymous collaborator \cite{A}, announced]\label{thm:ubl}
Let $N\le\sigma$ be positive integers, let $K\subset\C$ be a number field of degree at most $\sigma$, and let $X\subset\C^N$ be the set of common zeros of a family of polynomials of degree at most $\sigma$. Suppose that the ideal $I(X)$ of all polynomials in $\C[x_1,\dots,x_N]$ that vanish on $X$ is prime, that $X$ is not a point, and that the fraction field of $\C[x_1,\dots,x_N]/I(X)$ is of general type over $\C$ in the sense of Definition~\ref{def:gt}. Then there is a polynomial $P\in\C[x_1,\dots,x_N]$ of degree at most $\ack(23,\sigma+1)$ that does not vanish identically on $X$ and vanishes at every point of $X\cap K^N$.
\end{theorem}

\begin{theorem}[L.~Alp\"oge and an anonymous collaborator \cite{A}, announced]\label{thm:count}
Let $F$ be a number field and $C$ a smooth, proper, geometrically integral curve over $F$ of genus $g\ge 2$. Then $\#C(F)\le\ack\bigl(11,\,g+[F:\Q]+5\bigr)$.
\end{theorem}

\begin{remark}[How these are read off the files]\label{rem:files}
Theorem~\ref{thm:ubl} is the clause \lean{Uniform} of the file \lean{UniformBombieriLang.lean}, for the field $k=\C$ and the empty set $t$ of transcendentals. The file's \lean{Uniformly} quantifies over an algebraically closed field $k$ of characteristic zero, over natural numbers $N\le\sigma$, over a set $t\subset k$ algebraically independent over $\Q$, over a field $K$ between $\Q(t)$ and $k$ of degree at most $\sigma$ over $\Q(t)$, and over a set $X\subset k^N$ cut out by polynomials of degree at most $\sigma$ (\lean{CutOutInWeight}); the bound it produces is $\ack(23,\sigma+1)$. The hypothesis of \lean{Uniform} is that $X$ dominates a variety of general type of positive dimension, in the following form (\lean{Dominates}): there are a point $\xi$ with coordinates in an extension field $L$ of $k$ such that the polynomials vanishing at $\xi$ are exactly those vanishing on $X$, and polynomials $a_1,\dots,a_e,b$ of degree at most $e$, such that the field generated over $k$ by the quotients $a_i(\xi)/b(\xi)$ is not $k$ and is of general type in the sense of Definition~\ref{def:gt} (\lean{GeneralType}, \lean{Regular}). In Theorem~\ref{thm:ubl} we have taken for $L$ the fraction field of $\C[x]/I(X)$, for $\xi$ the classes of the coordinates, $e=N$, $a_i=x_i$ and $b=1$, so that the field in question is $L$ itself. The conclusion is the one stated; \lean{points K X} is $X\cap K^N$. The file has two further clauses, \lean{Lang} and \lean{Count}, which we do not use.

Theorem~\ref{thm:count} is the clause \lean{Count} of the file \lean{UniformMordellCountSharp.lean}. There a curve over $F$ is a scheme that is smooth of relative dimension one, proper and geometrically integral over $F$ (\lean{SmoothCurve}), its genus is the dimension of the space of differentials of its function field that are regular at every point (\lean{genus}), its points are the sections of the structure morphism (\lean{Point}), and the bound is $\ack(11,b+5)$ at $b=g+[F:\Q]$ (\lean{UniformPoints}). The clause \lean{Model} of that file is not used.
\end{remark}

The next lemma is what allows us to apply Theorem~\ref{thm:ubl} to a variety that is of general type in the usual sense. Its proof is the routine translation between pluricanonical forms and the determinants of Definition~\ref{def:gt}; the one point to watch is that the definition quantifies over all discrete valuation rings of the function field, not only over those of prime divisors on a model.

\begin{lemma}\label{lem:dictionary}
Let $k$ be an algebraically closed field of characteristic zero and $M$ a smooth projective variety over $k$ of dimension $n\ge 1$ whose canonical class is big. Then the function field of $M$ is of general type over $k$ in the sense of Definition~\ref{def:gt}.
\end{lemma}

\begin{proof}
Let $F=k(M)$. Since $K_M$ is big, there is $r\ge 1$ such that the quotients of nonzero sections of $\omega_M^{\otimes r}$ generate a field of transcendence degree $n$ over $k$. Fix a nonzero section $s_0$. The quotients $s/s_0$ generate the same field, so we can choose sections $s_1,\dots,s_n$ such that $z_i=s_i/s_0$ is a transcendence basis of $F$ over $k$. As the characteristic is zero, $F$ is finite and separable over $k(z_1,\dots,z_n)$, and there are unique $k$-derivations $\partial_i$ of $F$ with $\partial_i z_j=\delta_{ij}$. Put $\eta=dz_1\wedge\dots\wedge dz_n$, a nonzero rational $n$-form, and write $s_0=g\,\eta^{\otimes r}$ with $g\in F^\times$; then $s_i=gz_i\,\eta^{\otimes r}$. For $t_1,\dots,t_n\in F$ we have $dt_j=\sum_i\partial_i(t_j)\,dz_i$, hence
\begin{equation}\label{eq:det}
dt_1\wedge\dots\wedge dt_n=\det\bigl(\partial_i t_j\bigr)\,\eta .
\end{equation}

Let $O$ be a discrete valuation ring with $k\subset O\subset F$ and fraction field $F$. Since $M$ is proper, $O$ dominates the local ring of a point $y$ of $M$; let $y_0$ be a closed point in the closure of $y$, so that $\cO_{M,y_0}\subset\cO_{M,y}\subset O$. Since $M$ is smooth at $y_0$, there are $t_1,\dots,t_n\in\cO_{M,y_0}$ whose differentials generate the module of differentials at $y_0$; then $(dt_1\wedge\dots\wedge dt_n)^{\otimes r}$ generates $\omega_M^{\otimes r}$ at $y_0$, and every section $s$ of $\omega_M^{\otimes r}$ is $c\,(dt_1\wedge\dots\wedge dt_n)^{\otimes r}$ with $c\in\cO_{M,y_0}\subset O$. For $s=s_0$, comparing with \eqref{eq:det} gives $g=c\cdot\det(\partial_it_j)^r$, and for $s=s_i$ it gives the same for $gz_i$. So $g,gz_1,\dots,gz_n$ are regular of weight $r$.
\end{proof}

\section{The quadric of M\"obius geometry and the distance covers}\label{sec:quadric}

\subsection{The quadric and its tangent sections}

Let $n\ge 2$ and let $Q$ be a positive definite quadratic form on $\R^n$ with bilinear form $\pair{x}{y}$, so that $Q(x)=\pair{x}{x}$. The case of interest is $Q(x)=|x|^2$; a general $Q$ appears after the change of coordinates of Section~\ref{sec:proofs}. The \emph{distance} of $x,y\in\R^n$ is $Q(x-y)^{1/2}$. We use the same letters for the complexified forms. On $\R^{n+2}=\R^n\times\R\times\R$, with coordinates $z=(x,u,v)$, consider the symmetric bilinear form
\[
\beta(z,z')=\pair{x}{x'}-\tfrac12\,(uv'+u'v),\qquad \beta(z,z)=Q(x)-uv,
\]
which has signature $(n+1,1)$. Let
\[
\cM=\bigl\{[x:u:v]\in\PP^{n+1}(\C)\;:\;Q(x)=uv\bigr\},
\]
a smooth quadric of dimension $n$. Its open subset $v=1$ is the affine space $\C^n$ with coordinate $x$, on which $u=Q(x)$. For $a\in\R^n$ put
\[
\widehat a=(a,Q(a),1),\qquad \hinf=(0,1,0).
\]
These are real vectors with $\beta(\widehat a,\widehat a)=\beta(\hinf,\hinf)=0$, so they define points $p_a=[\widehat a]$ and $p_\infty=[\hinf]$ of $\cM$. A direct computation gives, for $z=(x,u,v)$ and $a,b\in\R^n$,
\begin{align}
\beta(\widehat a,z)&=-\tfrac12\,\ell_a(z),\quad \ell_a(z)=u-2\pair{a}{x}+Q(a)\,v, & \beta(\hinf,z)&=-\tfrac12\,v,\label{eq:ell}\\
\beta(\widehat a,\widehat b)&=-\tfrac12\,Q(a-b), & \beta(\widehat a,\hinf)&=-\tfrac12 .\label{eq:pairings}
\end{align}
We put $\ell_\infty=v$. By \eqref{eq:ell} the tangent hyperplane to $\cM$ at $p_a$ is $\ell_a=0$ and the one at $p_\infty$ is $\ell_\infty=0$. We write
\[
D_a=\cM\cap\{\ell_a=0\},\qquad D_\infty=\cM\cap\{\ell_\infty=0\}
\]
for the tangent hyperplane sections, and for $w=\widehat a$ or $w=\hinf$ also $D_w$ and $p_w$ for $D_a$, $p_a$ or $D_\infty$, $p_\infty$. On the open subset $v=1$,
\begin{equation}\label{eq:distance}
\frac{\ell_a}{\ell_\infty}=Q(x)-2\pair{a}{x}+Q(a)=Q(x-a).
\end{equation}
So the squared distance from $a$ is the quotient of the equations of the tangent sections at $p_a$ and at $p_\infty$. This is the classical model of M\"obius geometry, in which $\R^n\cup\{\infty\}$ is the set of real points of $\cM$ and the spheres are the hyperplane sections (see the book of Cecil \cite[Chapter~2]{Ce}); the $D_a$ are the spheres of radius zero.

\begin{definition}\label{def:G}
A finite set $\cW$ of vectors of the form $\widehat a$ $(a\in\R^n)$ or $\hinf$ is \emph{in general position} if every subset of at most $n+1$ of its vectors is linearly independent. Distinct points $a_1,\dots,a_m\in\R^n$ \emph{satisfy condition~{\rm(G)}} if the set $\{\widehat a_1,\dots,\widehat a_m,\hinf\}$ is in general position.
\end{definition}

If $\varphi(c)=a_0+Ec$ is an affine bijection of $\R^n$ and $Q'(c)=Q(Ec)$, then $\widehat{\varphi(c)}$, formed with $Q$, is the image of $\widehat c$, formed with $Q'$, under the linear automorphism $(c,u,v)\mapsto(Ec+va_0,\;u+2\pair{a_0}{Ec}+vQ(a_0),\;v)$ of $\R^{n+2}$, which fixes $\hinf$. So general position does not depend on the choice of such coordinates.

\begin{lemma}\label{lem:G}
Let $a_1,\dots,a_m$ be distinct points of $\R^n$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If every family of at most $n+1$ of the points is affinely independent, then the points satisfy \textup{(G)}.
\item If $n=2$, then the points satisfy \textup{(G)}.
\item If $m\ge n$, then the points satisfy \textup{(G)} if and only if no $n+1$ of them lie on a common sphere of dimension $n-2$ and no $n$ of them lie in a common affine subspace of dimension $n-2$. For $n=3$ this means that no three of the points are on a line and no four on a circle.
\end{enumerate}
\end{lemma}

Here a sphere is a set $Q(x-c)=r^2$ with $r>0$, and a sphere of dimension $n-2$ is the intersection of a sphere with a hyperplane, when it has more than one point.

\begin{proof}
Consider a relation $\sum_{i\in I}c_i\widehat a_i+c\,\hinf=0$, where $|I|\le n+1$, and $|I|\le n$ if $c\ne0$. Its components in $x$ and in $v$ say that $\sum c_ia_i=0$ and $\sum c_i=0$.

(a) This is an affine dependence among at most $n+1$ of the points, so all $c_i$ vanish, and then $c=0$.

(b) Here $|I|\le 3$. If the points $a_i$, $i\in I$, are affinely independent we conclude as in (a); this covers $|I|\le 2$. Otherwise $|I|=3$, $c=0$, and the three points lie on a line: $a_i=p+\tau_iw$ with distinct $\tau_i\in\R$ and $w\ne 0$. Then $\sum c_i\tau_i=0$, and the component in $u$ of the relation is $\sum c_iQ(a_i)=Q(w)\sum c_i\tau_i^2=0$. As $Q(w)>0$, the $c_i$ satisfy the three equations $\sum c_i\tau_i^e=0$, $e=0,1,2$, and vanish by Vandermonde.

(c) As $m\ge n$, every family of at most $n+1$ of the vectors is part of a family of exactly $n+1$ of them, so \textup{(G)} says that every $n+1$ of the vectors are linearly independent. Now $n+1$ vectors of $\R^{n+2}$ are dependent if and only if two linearly independent linear forms $\beta(\omega,\,\cdot\,)$, $\beta(\omega',\,\cdot\,)$ vanish on all of them. For $\omega=(\omega_x,\omega_u,\omega_v)$ we have $-2\beta(\omega,\widehat a)=\omega_vQ(a)-2\pair{\omega_x}{a}+\omega_u$ and $-2\beta(\omega,\hinf)=\omega_v$. So the points $a$ with $\beta(\omega,\widehat a)=0$ form a sphere, a point or the empty set if $\omega_v\ne0$, and a hyperplane or the empty set if $\omega_v=0$; and $\beta(\omega,\hinf)=0$ means $\omega_v=0$. The pencil spanned by $\omega$ and $\omega'$ contains a form with $\omega_v=0$, and the common zeros in $\R^n$ of the pencil are the intersection of a hyperplane with a sphere or with a second hyperplane. If this intersection has more than one point, it is a sphere of dimension $n-2$ or an affine subspace of dimension $n-2$, and the second if both $\omega_v$ and $\omega'_v$ vanish. Conversely each such set is the set of common zeros of such a pencil. Hence $n+1$ of the vectors $\widehat a_i$ are dependent if and only if the $n+1$ points lie on a common sphere of dimension $n-2$ or in a common affine subspace of dimension $n-2$; and $n$ of the vectors $\widehat a_i$ together with $\hinf$ are dependent if and only if the $n$ points lie in a common affine subspace of dimension $n-2$. Since $n+1$ points in an affine subspace include $n$ points in it, this is the first statement; and for $n=3$ a sphere of dimension one is a circle.
\end{proof}

\begin{lemma}\label{lem:lorentz}
Let $w_1,\dots,w_k$, $k\ge 2$, be linearly independent vectors among the $\widehat a$ $(a\in\R^n)$ and $\hinf$, and $W$ their real span. Then $\beta$ is nondegenerate on $W$ and positive definite on $W^\perp$.
\end{lemma}

\begin{proof}
By \eqref{eq:pairings}, $\beta(w_1,w_2)<0$, so $\tau=w_1+w_2$ satisfies $\beta(\tau,\tau)=2\beta(w_1,w_2)<0$. Since $\beta$ has signature $(n+1,1)$, it is positive definite on $\tau^\perp$. Now $W=\R\tau\oplus(W\cap\tau^\perp)$ is an orthogonal sum of a negative line and a positive definite space, so $\beta$ is nondegenerate on $W$; and $W^\perp\subset\tau^\perp$.
\end{proof}

\begin{proposition}\label{prop:sections}
Let $\cW$ be a set of vectors in general position, as in Definition~\ref{def:G}.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $w\in\cW$ the divisor $D_w$ is reduced, and singular only at $p_w$. In suitable local analytic coordinates $x_1,\dots,x_n$ of $\cM$ at $p_w$ it is $x_1^2+\dots+x_n^2=0$. The point $p_w$ lies on no $D_{w'}$ with $w'\in\cW$, $w'\ne w$.
\item No point of $\cM$ lies on $n+1$ of the divisors $D_w$, $w\in\cW$.
\item Let $z\in\cM$ be a point that is none of the $p_w$, and let $D_{w_1},\dots,D_{w_k}$ be the divisors among the $D_w$, $w\in\cW$, that pass through $z$. Then local equations of $D_{w_1},\dots,D_{w_k}$ at $z$ are part of a system of local coordinates of $\cM$ at $z$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The section $D_w=\cM\cap\PP(w^\perp)$ is the cone with vertex $p_w$ over the quadric defined by $\beta$ on $w^\perp/\C w$, where $\beta$ is nondegenerate; so $D_w$ is singular only at $p_w$. On the open subset $v=1$, with coordinate $x$, the section $D_a$ is $Q(x-a)=0$. On the open subset $u=1$, where $x$ is again a coordinate and $v=Q(x)$, the section $D_\infty$ is $Q(x)=0$. This gives the local form, and $D_w$ is reduced. The last assertion is \eqref{eq:pairings}: $\ell_a(\widehat b)=Q(a-b)\ne0$ for $a\ne b$, and $\ell_a(\hinf)=\ell_\infty(\widehat a)=1$.

(ii) and (iii). Let $z=[\zeta]$ lie on $D_{w_1},\dots,D_{w_k}$ with distinct $w_j\in\cW$ and $1\le k\le n+1$. The $w_j$ are linearly independent; let $W$ be their real span. By \eqref{eq:ell}, $\zeta$ is orthogonal to $W$, and $\beta(\zeta,\zeta)=0$. If $k=n+1$, then $W^\perp$ is a line on which $\beta$ is definite by Lemma~\ref{lem:lorentz}, and its complexification contains no isotropic vector except $0$: this proves (ii). For (iii), the tangent space of $\cM$ at $z$ is $\zeta^\perp/\C\zeta$, and the differential at $z$ of a local equation of $D_{w_j}$ is a nonzero multiple of the linear form $\beta(w_j,\,\cdot\,)$ on it. Suppose that $\sum c_j\beta(w_j,\,\cdot\,)$ vanishes on $\zeta^\perp$. Then $\sum c_jw_j$ lies in $(\zeta^\perp)^\perp=\C\zeta$. If $k=1$, this gives $c_1=0$, because $z\ne p_{w_1}$. If $k\ge 2$, then $\sum c_jw_j$ lies in $W_\C$ and $\zeta$ in $W_\C^\perp$, and $W_\C\cap W_\C^\perp=0$ by Lemma~\ref{lem:lorentz}; so $\sum c_jw_j=0$ and all $c_j$ vanish. Hence the differentials are linearly independent.
\end{proof}

\subsection{The cover defined by the distances to \texorpdfstring{$m$}{m} points}

Let $a_1,\dots,a_m$ be distinct points of $\R^n$ and put
\[
q_i=\ell_{a_i}/\ell_\infty\in\C(\cM)=\C(x_1,\dots,x_n),\qquad q_i(x)=Q(x-a_i).
\]
Let $L_m$ be the field obtained from $\C(\cM)$ by adjoining square roots of $q_1,\dots,q_m$, and let $\pi\colon Z_m\to\cM$ be the normalization of $\cM$ in $L_m$. An \emph{ordinary double point} is a point at which a variety of dimension $n$ is analytically isomorphic to $y^2=x_1^2+\dots+x_n^2$ at the origin.

\begin{proposition}\label{prop:cover}
Suppose that $a_1,\dots,a_m$ satisfy \textup{(G)} and that $m\ge n$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The classes of $q_1,\dots,q_m$ in $\C(\cM)^\times/(\C(\cM)^\times)^2$ are linearly independent over $\mathbb{F}_2$. So $L_m$ has degree $2^m$ over $\C(\cM)$, with Galois group $(\mathbb{Z}/2)^m$.
\item $Z_m$ is smooth outside the fibres of $\pi$ over $p_{a_1},\dots,p_{a_m},p_\infty$. Each of these fibres has $2^{m-1}$ points, and each of them is an ordinary double point of $Z_m$.
\item $2K_{Z_m}$ is linearly equivalent to $\pi^*\cO_{\cM}(m+1-2n)$.
\item $Z_m$ is of general type if and only if $m\ge 2n$. Its Kodaira dimension is $0$ if $m=2n-1$, and $-\infty$ if $m\le 2n-2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The idea is in Section~\ref{ssec:idea}: by Proposition~\ref{prop:sections} the branch divisor is as simple as it can be, and the local structure of the cover is then read off at three kinds of points. Reading the singularities of the distance cover from the position of the branch curves is the method of \cite[\S1]{T} and \cite[Lemmas~5.2 and~5.3]{ABT} for the plane. What differs here is the base: on $\cM$ no point needs more than an ordinary double point, in any dimension.

(a) This is the algebraic form of the monodromy argument by which Tao shows that the surface $V$ is irreducible \cite[the paragraph before Claim~3]{T}. Let $E_i$ be an irreducible component of $D_{a_i}$. It passes through the vertex $p_{a_i}$ of the cone $D_{a_i}$, which by Proposition~\ref{prop:sections}(i) lies on no other of the divisors $D_{a_j}$, $D_\infty$; so $E_i$ is contained in none of them, and $\ell_{a_i}$ vanishes to order one along $E_i$ because $D_{a_i}$ is reduced. So the order of $q_j$ along $E_i$ is $1$ for $j=i$ and $0$ for $j\ne i$, and a product $\prod q_j^{e_j}$ can be a square only if all $e_j$ are even.

(b) Near a point $z\in\cM$ the cover $Z_m$ is the normalization of the variety $y_i^2=g_i$, $1\le i\le m$, for any functions $g_1,\dots,g_m$ that are regular at $z$ and generate the same subgroup of $\C(\cM)^\times/(\C(\cM)^\times)^2$ as $q_1,\dots,q_m$. A function that is a unit at $z$ has a square root in the ring of germs of analytic functions at $z$, and the choice of square roots of the units among the $g_i$ splits the normalization into isomorphic pieces.

\emph{First case: $z$ is none of the points $p_{a_i}$, $p_\infty$.} Let $k\le n$ be the number of the divisors $D_{a_i}$, $D_\infty$ through $z$. If $z\notin D_\infty$, take $g_i=q_i$: for the $k$ indices with $z\in D_{a_i}$ this is a local equation of $D_{a_i}$, and for the others it is a unit. If $z\in D_\infty$, then at most $n-1<m$ of the $D_{a_i}$ pass through $z$, so there is an index $i_0$ with $z\notin D_{a_{i_0}}$; take $g_{i_0}=1/q_{i_0}=\ell_\infty/\ell_{a_{i_0}}$, a local equation of $D_\infty$, and $g_i=q_i/q_{i_0}=\ell_{a_i}/\ell_{a_{i_0}}$ for $i\ne i_0$, which is a local equation of $D_{a_i}$ if $z\in D_{a_i}$ and a unit otherwise. In both cases Proposition~\ref{prop:sections}(iii) gives local coordinates $t_1,\dots,t_n$ at $z$ such that $k$ of the $g_i$ are $t_1,\dots,t_k$ and the others are units. Each piece of the normalization is then $s_j^2=t_j$, $1\le j\le k$, which is smooth with coordinates $s_1,\dots,s_k,t_{k+1},\dots,t_n$. There are $2^{m-k}$ pieces, and $\pi$ is ramified exactly along the $s_j=0$, with index $2$.

\emph{Second case: $z=p_{a_i}$.} On the open subset $v=1$ take $g_j=q_j$. By Proposition~\ref{prop:sections}(i) the $q_j$ with $j\ne i$ are units at $z$, and $q_i=Q(x-a_i)$. Each of the $2^{m-1}$ pieces is $y^2=Q(x-a_i)$, which is normal and has an ordinary double point.

\emph{Third case: $z=p_\infty$.} On the open subset $u=1$, with coordinate $x$ and $v=Q(x)$, the forms $\ell_{a_i}=1-2\pair{a_i}{x}+Q(a_i)Q(x)$ are units at $z$. Take $g_1=1/q_1=Q(x)/\ell_{a_1}$ and $g_i=q_i/q_1=\ell_{a_i}/\ell_{a_1}$ for $i\ge 2$. Each of the $2^{m-1}$ pieces is $y^2=Q(x)/\ell_{a_1}$, again an ordinary double point.

(c) By (b), $\pi$ is \'etale over the complement of the divisors $D_{a_i}$, $D_\infty$ and has ramification index $2$ along every component of their preimages. So on the smooth locus of $Z_m$ we have $K_{Z_m}=\pi^*K_{\cM}+R$ with $2R=\pi^*(D_{a_1}+\dots+D_{a_m}+D_\infty)$. As $Z_m$ is normal with isolated singular points, the same holds for divisor classes on $Z_m$, and since $K_{\cM}=\cO_{\cM}(-n)$ and each tangent section is a hyperplane section, $2K_{Z_m}\sim\pi^*\cO_{\cM}(m+1-2n)$.

(d) Let $f\colon\widetilde Z\to Z_m$ be the blow-up of the singular points. At an ordinary double point $y^2=x_1^2+\dots+x_n^2$ the blow-up of the origin of $\C^{n+1}$ has canonical class the pull-back plus $n$ times the exceptional divisor, and the strict transform of the hypersurface is its pull-back minus twice the exceptional divisor. This strict transform is smooth and meets the exceptional divisor in a smooth quadric. So $\widetilde Z$ is smooth, its exceptional divisors $E$ are smooth quadrics, and by adjunction $K_{\widetilde Z}=f^*K_{Z_m}+(n-2)\sum E$. Hence
\[
2K_{\widetilde Z}\sim f^*\pi^*\cO_{\cM}(m+1-2n)+2(n-2)\textstyle\sum E ,
\]
where the last term is effective and exceptional because $n\ge 2$. If $m\ge 2n$, the first term is the pull-back of an ample class by a generically finite morphism, hence big, and $K_{\widetilde Z}$ is big. If $m\le 2n-1$, then for every $l\ge 1$ the space $H^0(\widetilde Z,2lK_{\widetilde Z})$ equals $H^0(Z_m,\pi^*\cO_{\cM}(l(m+1-2n)))$, which is $\C$ for $m=2n-1$ and $0$ for $m\le 2n-2$; so the Kodaira dimension is $0$ in the first case and $-\infty$ in the second.
\end{proof}

\begin{corollary}\label{cor:affine}
Suppose that $a_1,\dots,a_m$ satisfy \textup{(G)} and that $m\ge n$. Let $J\subset\C[x_1,\dots,x_n,y_1,\dots,y_m]$ be the ideal generated by the polynomials $y_i^2-Q(x-a_i)$, $1\le i\le m$, and $X_m\subset\C^{n+m}$ its zero set. Then the ring $\C[x,y]/J$ is a free $\C[x]$-module with basis the monomials $y_1^{e_1}\cdots y_m^{e_m}$, $e_i\in\{0,1\}$; it is an integral domain with fraction field $L_m$; and $J$ is the ideal of all polynomials that vanish on $X_m$. In particular $X_m$ is of general type if and only if $m\ge 2n$.
\end{corollary}

\begin{proof}
The generators are monic in the distinct variables $y_i$, which gives the basis. Tensoring with $\C(x)$ gives a $\C(x)$-algebra of dimension $2^m$ that maps onto $L_m$; by Proposition~\ref{prop:cover}(a) the two have the same dimension, so the map is an isomorphism. Since a free module embeds in its tensor product with the fraction field, $\C[x,y]/J$ is a domain with fraction field $L_m$. So $J$ is prime, and by the Nullstellensatz it is the ideal of $X_m$. The last assertion is Proposition~\ref{prop:cover}(d).
\end{proof}

\begin{remark}[The plane, and the closure in projective space]\label{rem:plane}
(1) For $n=2$ and $Q(x)=|x|^2$, the quadric $\cM$ is $\PP^1\times\PP^1$ with the coordinates $x_1+ix_2$ and $x_1-ix_2$; each $D_a$ is the pair of lines of the two rulings through $p_a$, and $D_\infty$ is the pair of lines at infinity. So $Z_4$ is the normalization of a $(\mathbb{Z}/2)^4$-cover of $\PP^1\times\PP^1$ branched over five lines of each ruling. Corvaja, Turchet and Zannier describe the surface of points at rational distance from four points in this way, as a cover of type $(2,2,2,2)$ of a blow-up of $\PP^1\times\PP^1$ branched over five lines of each ruling \cite[Section~6, proof of Proposition~24]{CTZ}, and the base $\PP^1\times\PP^1$ with these coordinates is the one of Shaffaf \cite[proof of Theorem~1]{S}. The surface $Z_4$ is birational to the surface $V$ of \cite[Claim~3]{T} and \cite[Section~5]{ABT}. By Proposition~\ref{prop:cover} it has $40$ ordinary double points: $32$ over the four points, which are the $32$ double points of \cite[\S1]{T} and \cite[Lemma~5.3]{ABT}, and $8$ over $p_\infty$, which replace the two singular points at infinity of the closure of $V$ in $\PP^6$. Since $K_{Z_4}=\tfrac12\pi^*\cO_{\cM}(1)$ and $\pi$ has degree $16$, we get $K_{Z_4}^2=\tfrac14\cdot 16\cdot 2=8$, and this is also the number $K^2$ of the minimal resolution of $Z_4$. The model of \cite{ABT} gives the same number: there $K^2=16$ on the closure of $V$, and each of the two points at infinity has discrepancy $-1$ and an exceptional curve of self-intersection $-4$ \cite[Lemma~5.3 and the proof of Proposition~5.1]{ABT}, so that the blow-up of the closure of $V$ at its singular points has $K^2=16-4-4=8$. For $m=3$ the canonical class of $Z_3$ is torsion, in accordance with \cite[Section~5]{CTZ}, where the surface of points at rational distance from three points is shown to be a K3 surface; so with one point fewer than $2n$ the method must fail, and it does.

(2) In the closure of $X_m$ in $\PP^{n+m}$, given by $y_i^2=Q(x-a_iz)$, all points with $z=0$, $y=0$ and $Q(x)=0$ are singular when $m\ge 3$, because there the gradients of the $m$ equations span a space of dimension at most two. These points form a quadric of dimension $n-2$; for $n=2$ they are the two points just mentioned.

(3) The two compactifications are related as follows, and this gives a second computation of the canonical class. Let $B$ be the blow-up of $\PP^n$, with coordinates $[x:z]$, along the quadric $Q(x)=z=0$; let $E$ be its exceptional divisor, $h$ the pull-back of the class of a hyperplane, and $T$ the strict transform of the hyperplane $z=0$, so that $T=h-E$. The quadrics through the centre map $B$ onto $\cM$ by $[x:z]\mapsto[xz:Q(x):z^2]$; this identifies $B$ with the blow-up of $\cM$ at $p_\infty$, with exceptional divisor $T$, and the pull-back of $\cO_{\cM}(1)$ is $H=2h-E$. On $B$ the function $q_i$ has divisor $\widetilde D_i-E-2T$, where $\widetilde D_i\sim 2h-E$ is the strict transform of the cone $Q(x-a_iz)=0$. So the normalization of $B$ in $L_m$ is ramified, with index two, exactly along the $\widetilde D_i$ and $E$, and its canonical class is the pull-back of
\[
K_B+\tfrac12\Bigl(\sum_{i=1}^m\widetilde D_i+E\Bigr)=(m-n-1)\,h-\tfrac{m-3}{2}\,E=\bigl(\tfrac{m+1}{2}-n\bigr)H+(n-2)\,T ,
\]
where we used $K_B=-(n+1)h+E$, $h=H-T$ and $E=H-2T$. The last expression is Proposition~\ref{prop:cover}(c), together with the discrepancy $n-2$ of the double points over $p_\infty$ found in the proof of (d). The middle one refers to the closure in $\PP^{n+m}$, whose canonical class is the pull-back of $(m-n-1)h$: as $E$ is a branch divisor, the divisor over $E$ has discrepancy $3-m$ with respect to that closure. For $n=2$ this is the value found by Ascher, Braune and Turchet at the two points at infinity \cite[proof of Proposition~5.1]{ABT}, and for $m=4$ it is $-1$, in accordance with Kov\'acs's remark that these two points are log canonical \cite{Ko}. In every dimension, then, the closure in projective space fails to be canonical along the quadric at infinity as soon as $m\ge 4$, and $\cM$ removes this defect.
\end{remark}

\subsection{The distance hypersurface}

Shaffaf's distance hypersurface is a double cover of $\cM$ instead of a $(\mathbb{Z}/2)^m$-cover, and its branch divisor is the sum of all the $D_{a_i}$, together with $D_\infty$ when $m$ is odd. It is therefore singular over all their intersections, and we need the following local statement.

\begin{lemma}\label{lem:monomial}
For $k\ge 1$ and $r\ge 0$ the hypersurface $w^2=t_1\cdots t_k$ in $\C^{1+k+r}$, with coordinates $w,t_1,\dots,t_k$ and $r$ further ones, has canonical singularities.
\end{lemma}

\begin{proof}
By induction on $k$; for $k=1$ the hypersurface is smooth. Let $k\ge 2$, and blow up $\C^{1+k+r}$ along the linear subspace $w=t_1=t_2=0$, of codimension $3$. The canonical class of the blow-up is the pull-back plus twice the exceptional divisor, and the hypersurface has multiplicity $2$ along the centre, so by adjunction the canonical class of its strict transform is the pull-back of that of the hypersurface. In the chart with coordinates $t_1$, $w'=w/t_1$, $t_2'=t_2/t_1$ the strict transform is $w'^2=t_2't_3\cdots t_k$, which is of the same form with $k-1$ in place of $k$; the same holds in the chart of $t_2$; and in the chart with coordinates $w$, $t_1/w$, $t_2/w$ it is $1=(t_1/w)(t_2/w)t_3\cdots t_k$, which is smooth. By induction the strict transform has canonical singularities, and so has the hypersurface.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:shaffaf}]
We take $Q(x)=|x|^2$. Let $\varepsilon\in\{0,1\}$ be the parity of $m$ and $c=(m+\varepsilon)/2$, and let $\cW$ consist of $\widehat a_1,\dots,\widehat a_m$, and of $\hinf$ if $\varepsilon=1$. By hypothesis $\cW$ is in general position. The form $s=\ell_{a_1}\cdots\ell_{a_m}\ell_\infty^{\varepsilon}$ is a section of $\cO_{\cM}(2c)$ whose divisor is $D=\sum_{w\in\cW}D_w$, and $s/\ell_\infty^{2c}=\prod_iq_i$ is the function $\prod_i|x-a_i|^2$. A component of $D_{a_1}$ passes through $p_{a_1}$, which lies on no other $D_{a_i}$ and not on $D_\infty$ by \eqref{eq:pairings}; so this function has order one along it. Hence it is not a square, and the hypersurface of the statement is irreducible. Let $\pi\colon Y\to\cM$ be the double cover $w^2=s$ in the total space of $\cO_{\cM}(c)$. Over the open subset $v=1$ it is that hypersurface. The divisor $D$ is reduced, and $Y$ is singular only over the singular points of $D$; hence $Y$ is normal, and by adjunction in the total space $K_Y=\pi^*\cO_{\cM}(c-n)$.

By Proposition~\ref{prop:sections}, at a point $z$ of $\cM$ that is none of the $p_w$ there are local coordinates $t_1,\dots,t_n$ in which $s=t_1\cdots t_k$ times a unit, where $k\le n$ is the number of the $D_w$ through $z$; so $Y$ is locally $w^2=t_1\cdots t_k$ and has canonical singularities by Lemma~\ref{lem:monomial}. At a point $p_w$ the section $s$ is a unit times a nondegenerate quadratic form in suitable coordinates, and $Y$ has an ordinary double point, which is canonical because $n\ge 2$, as in the proof of Proposition~\ref{prop:cover}(d). So $Y$ has canonical singularities, and for a resolution $f\colon\widetilde Y\to Y$ and every $l\ge 1$ we have $H^0(\widetilde Y,lK_{\widetilde Y})=H^0(Y,\pi^*\cO_{\cM}(l(c-n)))$, with $K_{\widetilde Y}-f^*K_Y$ effective. If $c>n$, then $K_Y$ is ample and $K_{\widetilde Y}$ is big. If $c\le n$, these spaces have dimension at most one, and $Y$ is not of general type. Finally $c>n$ means $m\ge 2n+1$.
\end{proof}

\begin{remark}\label{rem:position}
(1) For $n=2$ the hypothesis of Proposition~\ref{prop:shaffaf} holds for any $m$ distinct points, by Lemma~\ref{lem:G}(b). So the distance surface of $m$ distinct points of the plane is of general type exactly when $m\ge 5$. For even $m\ge 6$ and points not on a line this is the theorem of Shaffaf \cite[Theorem~1]{S}.

(2) For $n=3$ and $m\ge 4$ the hypothesis of Proposition~\ref{prop:shaffaf} means, by the proof of Lemma~\ref{lem:G}(c), that no four of the points lie on a circle or on a line, and for odd $m$ also that no three lie on a line.

(3) Shaffaf asked the question for points of $\R^n$ that are not all in a hyperplane. For $n\ge 3$ some condition on the position is needed beyond the points being distinct. If the points lie on a line, say the $x_1$-axis, then $\prod_i|x-a_i|^2$ is a function of $x_1$ and $\rho=x_2^2+\dots+x_n^2$ alone, the fibres of the map $(x,w)\mapsto(x_1,\rho,w)$ on the hypersurface are affine quadrics of dimension $n-2\ge 1$, and the hypersurface is covered by rational curves; it is not of general type, whatever $m$ is. These points lie in a hyperplane. Whether ``not all in a hyperplane'' suffices, we do not know.
\end{remark}

\section{Proofs of Theorems~\ref{thm:anchored} and~\ref{thm:main}}\label{sec:proofs}

The points of a rational-distance set need not have rational coordinates. The next lemma replaces the Euclidean coordinates by coordinates in which they do, at the price of a general positive definite form; in the plane the usual way to do this is the normal form $(r_1,r_2\sqrt{k})$ of Kemnitz \cite{Ke} (see \cite[Lemma~3.4]{SdZ}, \cite[Lemma~2]{S}, \cite[Lemma~3.1]{ABT}). In $\R^n$ the same polarization identity, with $n+1$ affinely independent points of the set, is used by Qiu to show that a rational-distance set not contained in a hyperplane is countable \cite[Section~1, after Theorem~1.2]{Q}.

\begin{lemma}\label{lem:gram}
Let $K\subset\R$ be a subfield and let $a_0,\dots,a_n\in\R^n$ be affinely independent points with $|a_i-a_j|^2\in K$ for all $i,j$. Put $e_j=a_j-a_0$ and $\varphi(c)=a_0+\sum_{j=1}^nc_je_j$ for $c\in\R^n$. Then $|\varphi(c)-\varphi(c')|^2=Q(c-c')$ for a positive definite quadratic form $Q$ with coefficients in $K$, and every $x\in\R^n$ with $|x-a_i|^2\in K$ for $0\le i\le n$ is $\varphi(c)$ for some $c\in K^n$.
\end{lemma}

\begin{proof}
The form is $Q(c)=\sum_{i,j}G_{ij}c_ic_j$ with $G_{ij}=e_i\cdot e_j=\tfrac12\bigl(|e_i|^2+|e_j|^2-|e_i-e_j|^2\bigr)\in K$. If $x=\varphi(c)$ is as in the statement, then $\sum_jG_{ij}c_j=(x-a_0)\cdot e_i=\tfrac12\bigl(|x-a_0|^2+|e_i|^2-|x-a_i|^2\bigr)\in K$ for every $i$, and $G$ is invertible over $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anchored}]
The last sentence of the theorem is Lemma~\ref{lem:G}. For the rest, the geometric input is Corollary~\ref{cor:affine}; what remains is to pass to rational coordinates, to check the hypotheses of Theorem~\ref{thm:ubl}, and to bring the polynomial it gives down to the $x$-space without losing control of its degree, which is done by a norm. Lifting the points to rational points of the distance cover is Tao's step \cite[Claim~3]{T}. The norm is elementary; it takes the place of the theorem of Hassett by which Ascher, Braune and Turchet bound the degree in the plane \cite[proof of Proposition~3.6]{ABT}.

\emph{Rational coordinates.} The points are not in one hyperplane, so after renumbering, $a_1,\dots,a_{n+1}$ are affinely independent. Lemma~\ref{lem:gram}, with $K=\Q$ and these $n+1$ points, gives an affine bijection $\varphi$ and a positive definite form $Q$ with rational coefficients. Put $b_i=\varphi^{-1}(a_i)$ for $1\le i\le 2n$ and $T=\varphi^{-1}(\Rat(a_1,\dots,a_{2n}))$. By the lemma, $b_i\in\Q^n$ and $T\subset\Q^n$; the distances are now computed with $Q$; and $b_1,\dots,b_{2n}$ satisfy (G) with respect to $Q$, by the remark after Definition~\ref{def:G}.

\emph{The uniform theorem.} Let $X\subset\C^{3n}$ be the set of zeros of the polynomials $y_i^2-Q(x-b_i)$, $1\le i\le 2n$, in the coordinates $(x,y)$. By Corollary~\ref{cor:affine} with $m=2n$, the ideal $J$ generated by these polynomials is prime and is the ideal of $X$, and the fraction field of $\C[x,y]/J$ is the function field of a smooth projective variety with big canonical class; by Lemma~\ref{lem:dictionary} it is of general type in the sense of Definition~\ref{def:gt}. We apply Theorem~\ref{thm:ubl} with $N=\sigma=3n$ and $K=\Q$: the equations have degree $2\le 3n$, and $X$ has dimension $n>0$. It gives a polynomial $P\in\C[x,y]$ of degree at most $\ack(23,3n+1)$, not in $J$, that vanishes on $X\cap\Q^{3n}$.

\emph{The norm.} For $\epsilon\in\{\pm1\}^{2n}$ the substitution $y_i\mapsto\epsilon_iy_i$ preserves $J$. Put
\[
\widetilde N(x,y)=\prod_{\epsilon\in\{\pm1\}^{2n}}P(x,\epsilon_1y_1,\dots,\epsilon_{2n}y_{2n}).
\]
No factor lies in $J$, and $J$ is prime, so $\widetilde N\notin J$. The polynomial $\widetilde N$ is invariant under every change of signs of the $y_i$, so it is a polynomial in $x$ and $y_1^2,\dots,y_{2n}^2$, of total degree at most $2^{2n}\deg P$ in $(x,y)$. Replacing each $y_i^2$ by $Q(x-b_i)$, which also has degree two, gives a polynomial $F_0\in\C[x]$ with
\[
\deg F_0\le 2^{2n}\ack(23,3n+1)=\Delta_n,\qquad F_0\equiv\widetilde N \pmod J ,
\]
so that $F_0\ne 0$. Let $c\in T$. Each $Q(c-b_i)$ is the square of a rational number $\rho_i$, so $(c,\rho)\in X\cap\Q^{3n}$ and $P(c,\rho)=0$. Hence $\widetilde N(c,\rho)=0$, and $F_0(c)=\widetilde N(c,\rho)=0$.

\emph{Conclusion.} The polynomials $\operatorname{Re}F_0$ and $\operatorname{Im}F_0$, obtained by taking real and imaginary parts of the coefficients, vanish on $T\subset\R^n$, and one of them is not zero; call it $F_1$. Then $F_1\circ\varphi^{-1}$ is a nonzero real polynomial of degree at most $\Delta_n$ that vanishes on $\Rat(a_1,\dots,a_{2n})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $S\subset\R^n$ be a rational-distance set. If $S$ lies in a hyperplane, a polynomial of degree one vanishes on it. Otherwise $S$ contains $n+1$ affinely independent points. Starting from these, add points of $S$ one at a time, as long as the selected points keep the property that every $n+1$ of them are affinely independent.

If $2n$ points $a_1,\dots,a_{2n}$ are reached, they are not in a hyperplane, their mutual distances are rational, and by Lemma~\ref{lem:G}(a) they satisfy the independence condition of Theorem~\ref{thm:anchored}. Since $S\subset\Rat(a_1,\dots,a_{2n})$, that theorem gives the polynomial.

If the selection stops with $k$ points, $n+1\le k<2n$, then every further point of $S$ is affinely dependent on some $n$ of the selected points, so it lies in the hyperplane through them; and each selected point lies in such a hyperplane as well. So $S$ lies in the union of at most $\binom{k}{n}\le\binom{2n-1}{n}<2^{2n}\le\Delta_n$ hyperplanes, and the product of their equations has the required degree.

The zero set of a nonzero real polynomial is closed with empty interior, and it is a proper Zariski-closed subset; so $S$ is not dense in any nonempty open subset of $\R^n$, and it is not Zariski dense.
\end{proof}

\begin{remark}[Distances in a number field]\label{rem:numberfield}
Tao remarks that with the conjecture over number fields one should get the same conclusion for sets with distances in a number field \cite[Remark~5]{T}. The proof above gives it. Let $K\subset\R$ be a number field and $S\subset\R^n$ a set any two points of which are at a distance that lies in $K$. Then $S$ is contained in the zero set of a nonzero real polynomial of degree at most $2^{2n}\ack(23,\max(3n,[K:\Q])+1)$. Indeed, Lemma~\ref{lem:gram} is stated for $K$, the points of the set then give points of $X\cap K^{3n}$, where $X$ is now defined by polynomials with coefficients in $K$, and Theorem~\ref{thm:ubl} applies with $N=3n$ and $\sigma=\max(3n,[K:\Q])$; the norm and the passage to a real polynomial go through word for word.
\end{remark}

\section{The plane: proofs of Theorem~\ref{thm:plane} and Corollary~\ref{cor:infinite}}\label{sec:plane}

We identify $\R^2$ with the real points of the affine part of $\PP^2(\C)$. A curve is \emph{real} if it is defined over $\R$, and a \emph{circle} is a real conic whose real points form a circle in the usual sense, as in \cite[Section~3]{ABT}. For a natural number $d$ put
\[
\nu(d)=2(d+2)^2+\ack(11,d^2+7)+3 ,
\]
an increasing function of $d$; the number $U$ of Theorem~\ref{thm:plane} is $\nu(\Delta)+2$.

\begin{lemma}\label{lem:component}
Let $S\subset\R^2$ be a rational-distance set and $C\subset\PP^2(\C)$ an irreducible curve of degree $d$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $C$ is not real, then $\#(S\cap C)\le d^2$.
\item If $C$ is a real line and at least five points of $S$ are not on $C$, then $\#(S\cap C)\le\ack(11,8)+3$.
\item If $C$ is real and $d\ge 3$, then $\#(S\cap C)\le\nu(d)$.
\item If $C$ is a real conic, and either $C$ is not a circle, or $C$ is a circle and at least four points of $S$ are not on $C$, then $\#(S\cap C)\le\nu(3)+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is the argument of Ascher, Braune and Turchet for their Proposition~3.4, in which the points of $S$ on $C$ are lifted to rational points of a double cover of $C$ of genus at least two, which they construct in \cite[Lemmas~3.2 and~3.3]{ABT} following Solymosi and de~Zeeuw \cite{SdZ}; the theorem of Caporaso, Harris and Mazur that they apply to this cover is replaced by Theorem~\ref{thm:count}, and we keep track of the constants.

(a) The real points of $C$ lie on $C$ and on its complex conjugate, a different irreducible curve of degree $d$; apply B\'ezout's theorem.

(b) If $C$ contains at most one point of $S$ there is nothing to prove; we set this case aside because the construction in \cite{ABT} uses two points of $S$ on $C$ to see that the line is defined over $\Q$ in their coordinates. Otherwise \cite[Lemma~3.3]{ABT}, for $d=1$, gives a smooth projective curve $E$ over $\Q$ of genus $2$ and a morphism $\psi\colon E\to C$ such that all points of $S\cap C$ but at most three lie in $\psi(E(\Q))$. By its construction $E$ is geometrically connected, hence geometrically integral, so Theorem~\ref{thm:count} with $F=\Q$ gives $\#E(\Q)\le\ack(11,8)$, and $\#(S\cap C)\le\#E(\Q)+3$.

(c) The curve $C$ has at most $(d-1)(d-2)/2$ singular points; let $S^\circ$ be the set $S$ without those of them that it contains. If $S^\circ\cap C$ has fewer than $d(d-1)+\tfrac52d+1$ points, then $\#(S\cap C)<\tfrac32d^2+2\le 2(d+2)^2$. Otherwise \cite[Lemma~3.3]{ABT} applies to $S^\circ$ and $C$, and gives a smooth projective, geometrically connected curve $E$ over $\Q$ of genus $g$, $2\le g\le d^2+1$, and a morphism $\psi\colon E\to C$ such that all points of $S^\circ\cap C$ but at most three lie in $\psi(E(\Q))$. By Theorem~\ref{thm:count}, $\#E(\Q)\le\ack(11,g+6)\le\ack(11,d^2+7)$, and $\#(S\cap C)\le\tfrac12(d-1)(d-2)+3+\ack(11,d^2+7)\le\nu(d)$.

(d) We may assume that $S\cap C$ contains a point $P$. Let $\iota$ be the inversion in the unit circle with centre $P$, and $S'=\iota(S\smallsetminus\{P\})\cup\{P\}$. This is a rational-distance set: for the images this is \cite[Lemma~3.3]{SdZ}, and the distance from $P$ to $\iota(A)$ is the inverse of the distance from $P$ to $A$. As in the proof of \cite[Proposition~3.4]{ABT}, the image $C'$ of $C$ under the birational involution of the plane that extends $\iota$ is a real line that does not contain $P$ if $C$ is a circle, and a real irreducible cubic otherwise. Indeed, if $P$ is the origin and $C$ has the equation $q(x)+L(x)=0$ with a quadratic form $q$ and a linear form $L\ne 0$, then $C'$ has the equation $q(x)+L(x)|x|^2=0$. If $C$ is a circle, $q$ is a nonzero multiple of $|x|^2$, and $C'$ is the line $q(x)/|x|^2+L(x)=0$. Otherwise $q$ and $L(x)|x|^2$ have no common factor: a common factor $L$ would make $C$ reducible, and a common factor $x_1\pm ix_2$ would make the real form $q$ a multiple of $|x|^2$. A polynomial whose only homogeneous parts are two coprime forms of consecutive degrees is irreducible, since in a factorization one of the factors has to be homogeneous. In the first case the four points of $S$ outside $C$ give four points of $S'$ outside $C'$, and $P$ is a fifth; so $\#(S'\cap C')\le\ack(11,8)+3\le\nu(3)$ by (b). In the second case $\#(S'\cap C')\le\nu(3)$ by (c). Since $\iota$ maps $(S\cap C)\smallsetminus\{P\}$ injectively into $S'\cap C'$, we get $\#(S\cap C)\le\nu(3)+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
By Theorem~\ref{thm:main} for $n=2$, the set $S$ lies on a real plane curve of degree at most $\Delta$. This curve has at most $\Delta$ irreducible components over $\C$, each of degree $d\le\Delta$. By hypothesis every real line misses at least five points of $S$ and every circle at least four, so Lemma~\ref{lem:component} applies to each component and shows that it contains at most $\max\{d^2,\,\nu(d),\,\nu(3)+1\}\le\nu(\Delta)+2=U$ points of $S$; here we use that $\Delta\ge 3$. Summing over the components gives $\#S\le\Delta U$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:infinite}]
This is the deduction of Tao \cite[Remark~5]{T} and of Shaffaf \cite[proof of Corollary~1]{S}, with Theorem~\ref{thm:main} in the place of the conjecture. Let $S$ be an infinite rational-distance set in the plane. By Theorem~\ref{thm:main} it lies in the zero set of a nonzero real polynomial, so infinitely many of its points lie in the zero set of one irreducible factor $f$ of this polynomial over $\R$. By the theorem of Solymosi and de~Zeeuw \cite[Theorem~2.1]{SdZ}, the curve $f=0$ has a component that is a line or a circle; as $f$ is irreducible over $\R$, the curve is this line or circle. By \cite[Theorem~2.2]{SdZ}, all points of $S$ but at most four, respectively three, lie on it.
\end{proof}

\begin{remark}
The proof of Corollary~\ref{cor:infinite} uses Theorem~\ref{thm:ubl}, through Theorem~\ref{thm:main}, and not Theorem~\ref{thm:count}. The corollary is also the contrapositive of the finiteness assertion of Theorem~\ref{thm:plane}, whose proof uses both announced theorems.
\end{remark}

\section{How this paper was produced and checked}\label{sec:checks}

This paper has no human author. The mathematics of Theorems~\ref{thm:main} and~\ref{thm:plane} and of Corollary~\ref{cor:infinite} (the choice of $2n$ points, the compactification over the quadric, the comparison with the predicates of the Lean files, the norm argument and the count in the plane) was developed on 7 and 8~December 2026 by GPT-6 Astra (OpenAI), ChatGPT Pro mode. The same model checked it in two ways on 8~December 2026: one instance, which had not seen the proofs, proved the two theorems again from their statements and the Lean files, and another instance reviewed the whole proof.

The present version was written on 8~December 2026 by Claude Fable 5.2 (Anthropic) at effort max. It worked through every step again, read the two Lean files in full, and read the statements cited from \cite{ABT}, \cite{CTZ}, \cite{Ko}, \cite{Q}, \cite{S}, \cite{SdZ} and \cite{T}, and the question \cite{Ch}, in the authors' own texts. It added the following, which have so far been checked only by the model that wrote them: Theorem~\ref{thm:anchored} as a separate statement, with condition (G) and Lemma~\ref{lem:G}(b) and~(c); Proposition~\ref{prop:cover} for general $m$; Proposition~\ref{prop:shaffaf} with Lemma~\ref{lem:monomial}; the form of Theorem~\ref{thm:plane} without an assumption of finiteness; and Remarks~\ref{rem:plane}, \ref{rem:position} and~\ref{rem:numberfield}. Besides the comparisons of Remark~\ref{rem:plane}, two computations were made for this version: the signature statement of Lemma~\ref{lem:lorentz} was confirmed in exact arithmetic on random rational points for $n=2,3,4$, and Proposition~\ref{prop:sections} was confirmed by Gr\"obner bases for six explicit points of $\R^3$ (every two and every three of the seven tangent sections meet transversally, and no four have a common point), with three collinear points and four concyclic points as controls, for which it fails as it must. The credits that version~2 had added to version~1 were prepared by Claude Opus 5.5 (Anthropic) at effort max; all of them were read again in the sources for this version. The two pages \cite{B} were read on the same day, and so were the abstract of \cite{KK} and the introduction of \cite{GIP} as far as its Corollary~1.3; the rest of these two papers was not read. The works \cite{AE}, \cite{CHM}, \cite{Ce}, \cite{F}, \cite{H}, \cite{Hu}, \cite{Ke}, \cite{MS}, \cite{P} and \cite{vL} are cited through the texts that quote them and were not read for this paper.

No human has checked the paper, and no part of it is formally verified.

\emph{Changes from version~2.} The title, the abstract and the introduction now name the problem, the authors of the announced theorems and the authors whose reductions are completed, and they state the question of Shaffaf as he posed it. The paper has been rewritten throughout. The statements of version~2 are all here: its Theorem~1.1 is Theorem~\ref{thm:main}, and its Theorem~1.2 is Theorem~\ref{thm:plane} with Corollary~\ref{cor:infinite}. Their proofs are the same in substance, with two exceptions: the step that made the exceptional polynomial rational has been replaced by taking a real part, and the statement on infinite sets is now deduced as Tao and Shaffaf deduce it, from the theorems of Solymosi and de~Zeeuw, so that it rests on one of the two announced theorems only.

\end{document}